\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{linkblue}{HTML}{174273}
\hypersetup{colorlinks=true,allcolors=linkblue,
  pdftitle={Exact mortality at half rank},pdfauthor={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\title{Exact mortality at half rank}
\author{}
\date{Source: \href{https://github.com/egilburg/aimath}{\nolinkurl{github.com/egilburg/aimath}}\\[0.6em]\small Revision r5 \(\cdot\) 21 December 2026 \(\cdot\) \href{https://github.com/egilburg/aimath/tree/exact_half_rank_mortality-r5/exact_half_rank_mortality}{Edition archive}}

\begin{document}
\maketitle

\newcommand{\ReportLeanVerified}{}
\section{Document status and AI disclosure}
This report is an AI-generated mathematical artifact maintained for readable
exposition, inspection, and reproducibility. It is not an academic manuscript.
The original mathematical contributions presented here were produced by AI;
established results are credited to their cited sources.
\ifdefined\ReportAIAttribution
\ReportAIAttribution
\else
The submitter reports using Astra and Gemini Neon for mathematical development
and cross-checking.
\fi

The report does not claim mathematical authorship, academic credit,
subject-matter expertise, peer review, or independent expert validation.
It should be assessed from its arguments, cited literature, and accompanying
verification evidence rather than treated as guaranteed correct, complete,
original, significant, or novel.
\ifdefined\ReportLeanVerified
Lean verification establishes only the encoded propositions from their encoded
assumptions in the recorded environment; it does not by itself verify the prose,
interpretation, literature coverage, novelty, or significance.
\else
The mathematical claims have not been formalized in Lean or otherwise
machine-verified beyond LLM review.
\fi

\begin{abstract}
For a finite mortal matrix monoid in dimension \(2r\) with least
positive rank \(r\), the largest shortest zero-word length is
\(\rho(r)+3\) over the reals and \(2\nu_2(r)+5\) over the complexes.
Here \(\rho\) is the Hurwitz--Radon number. At most three supplied
matrices attain either bound. At half rank the contact table gives
isometries whose pairwise differences are isometries, so that
Hurwitz--Radon and Clifford bounds give the exact constants.
The same real threshold holds in dimension \(2r+1\) for \(r\ge2\).
\end{abstract}

\noindent\textbf{MSC 2020.} 20M20, 20M30, 15A66.\\
\textbf{Keywords.} Matrix mortality, finite monoids, Hurwitz--Radon number.

\section{The exact thresholds}

The zero product is the matrix analogue of a word that kills every
path in a partial automaton. For partial transformations on \(d\)
states, Rystsov's sharp bound is \(d(d+1)/2\) \cite{Rystsov}.
See \cite[Lemma 2.7 and the paragraph following it]{AS} for the bound
and its sharpness.
Kiefer and Mascle give a \(d^5\) bound for finite monoids of
nonnegative integer matrices, including unambiguous transition
monoids \cite{KM}. In the general finite rational setting,
Almeida and Steinberg give a dimension-only bound of
\((2d-1)^{d^2}-1\) for \(d\ge2\) \cite{AS}.
Kiefer and Ryzhikov give \(3^{d^2}\), improving the exponential
dependence on dimension \cite[Theorem 29]{KR}.
Bumpus et al. give earlier bounds for reaching arbitrary elements
in finite rational monoids \cite{BHKST}. Steinberg gives another
proof of the irreducible size bound used by Kiefer and Ryzhikov
\cite{Steinberg}.

Let \(\F\) be \(\R\) or \(\C\). Fix a finite alphabet of matrices
generating a finite monoid \(S\) on \(\F^d\). If \(0\in S\), write
\(\ell_0\) for the length of the shortest supplied word acting as
zero. We let \(r\) be the least rank of a nonzero element of \(S\).
The maximum below is over arbitrary finite alphabets.
Irreducibility is over the stated field.
Write \(\nu_2(r)\) for the exponent of \(2\) in \(r\), and put
\(\rho(r)=8a+2^b\) when \(\nu_2(r)=4a+b\) and \(0\le b<4\).

\begin{theorem}\label{thm:half}
In dimension \(2r\), for every \(r\ge1\), the maximum of \(\ell_0\)
among the mortal monoids with least positive rank \(r\) is
\[
  \begin{cases}
     \rho(r)+3 & \F=\R,\\
     2\nu_2(r)+5 & \F=\C .
  \end{cases}
\]
Both maxima are attained by irreducible actions generated by at
most three matrices.
\end{theorem}

\begin{theorem}\label{thm:extra}
Over \(\R\), in dimension \(2r+1\) for \(r\ge2\), the same maximum
is \(\rho(r)+3\), attained by at most three matrices.
\end{theorem}

At half rank, two rank-\(r\) column spaces with zero intersection
fill the ambient space. The two corresponding anchor rows then
determine each remaining column by its contacts. The zero diagonal
forces the off-diagonal blocks to be differences of isometries. With one
extra dimension the same argument leaves a rank-one term. These
are the geometric reasons for the two regimes above.
The general quadratic question for finite rational matrices
discussed in \cite[Section 1]{KR} concerns all rank floors.
Our exact values are logarithmic in the worst case at half rank.

Viewing a complex action as real preserves its finite product monoid
and its zero words. Both the dimension and the least positive rank
double, so the real case of Theorem~\ref{thm:half} gives the complex
upper bound \(\rho(2r)+3\). At \(r=4\) this gives eleven, above the
exact complex value of nine.

At rank one the real extremum is four. On \(\R^2\) take
\[
 U=\begin{pmatrix}1&-1\\1&0\end{pmatrix},
 \qquad H=\begin{pmatrix}1&0\\0&0\end{pmatrix}.
\]
The first coordinates of \(U^j e_1\) for \(0\le j<6\) are
\(1,1,0,-1,-1,0\), and \(U^6=I\). Products with \(H\) are determined
by two outer powers of \(U\) and a multiplier in \(\{0,\pm1\}\).
Thus the monoid is finite and the first zero is \(HU^2H\).
Over \(\C\) the extremum is five, and Section~\ref{sec:boundary}
shows that three letters are necessary.

\section{From products to contact profiles}

For an idempotent \(E\in S\) write \(W=\im E\). The block table
\[
                 P_{A,B}=EAB|_W\qquad(A,B\in S)
\]
tests the column map \(B|_W\) by the row map \(EA\).
The use of row and column spaces at minimum rank is also central
to Kiefer and Ryzhikov's size bound \cite[Sections 3--5]{KR}.
A row or column \emph{profile} records which of its contacts are
nonzero. A profile is \emph{active} if it has a nonzero contact.
Write \(0\) for the all-zero profile. Since a profile records only
the zero status, a letter \(a\) acts on column profiles by
\(B\mapsto aB\) and on row profiles by \(A\mapsto Aa\).
These maps are well defined because either substitution
can be tested by making the other substitution on the opposite side.
Denote the maps by \(f_a\) and \(g_a\), respectively. For the bit
\(\chi(y,x)\) of the contact between row \(y\) and column \(x\),
\[
             \chi\bigl(y,f_a(x)\bigr)=\chi\bigl(g_a(y),x\bigr).
\]

\begin{lemma}[A rank-\(r\) corner]\label{lem:corner}
Suppose \(2r\le d<3r\) and \(\ell_0>3\).
There is an idempotent \(E\) of rank \(r\) for which the nonzero
restrictions \(G=(ESE\setminus\{0\})|_W\) form a group.
Some contact is zero between an active row and an active column.
Moreover, for a product \(M\in S\),
\[
       M=0\quad\Longleftrightarrow\quad EAMB|_W=0
                   \quad\text{for every }A,B\in S.
\]
\end{lemma}

\begin{proof}
Apply a zero word to an image of rank \(r\), and let \(h\) be the
first letter to kill it. Until that letter the image still has rank
\(r\). By the length hypothesis \(h\ne0\), so \(r\le\rk h\le d-r<2r\).
If \(h\) is nilpotent of index \(j\ge3\), the number of its largest
Jordan blocks is \(\rk h^{j-1}\ge r\), making \(\rk h\ge(j-1)r\).
This is impossible. The case \(h^2=0\) is also excluded by the
length hypothesis. Take an idempotent power \(e\) of \(h\)
of rank \(s\in[r,2r)\).

Two nonzero elements of \(eSe\) cannot multiply to zero, since
their ranks are at least \(r\) on an \(s\)-space. Take an element
of smallest nonzero rank \(t\) in \(eSe\) and an idempotent
power \(E\) of it, still of rank \(t\). We have \(eE=Ee=E\).
Every nonzero element of \(ESE\) has rank \(t\) and factors
through \(W=\im E\). Its restriction is invertible there, so
\(G=(ESE\setminus\{0\})|_W\) is a finite group.

\emph{All active rows meet all active columns.}
In this case there is just one active column profile.
Along a zero word some letter \(a\) takes that profile to zero.
The column of \(B=I\) is active, as \(P_{I,I}=I|_W\), so \(EaE=0\).
Successively,
\[
  eaE=(e-E)aE=0,\quad eae=ea(e-E)=0,\quad
  hae=(h-he)ae=0,\quad hah=ha(h-eh)=0 .
\]
Each left side belongs to \(S\). The first two right sides have rank
at most \(s-t<r\). The last two have rank at most \(\rk h-s<r\),
since \(h\) preserves the splitting for \(e\) and is invertible on
\(\im e\). Thus \(hah=0\) contradicts \(\ell_0>3\).

\emph{A zero contact between active profiles.}
Choose one nonzero contact in its row and one in its column.
The resulting two-by-two block minor has rank \(2t\), since its
two cross contacts are invertible. Put
\[
     L=\sum_{B\in S}BW,\qquad N=\bigcap_{A\in S}\ker(EA).
\]
Both spaces are invariant. The contact table factors through
the map onto \(L\) given by summing the column maps, followed by
the map on \(L\) given by all the row tests, with kernel \(L\cap N\).
Therefore \(\dim L/(L\cap N)\ge2t\). If all contacts of \(M\)
vanish, the image of \(L\) under \(M\) lies in \(L\cap N\). Its
rank on the whole space is at most
\[
        \dim(L\cap N)+\operatorname{codim}L\le d-2t<r.
\]
So \(M=0\). In particular a product of rank \(r\) has some
nonzero contact in \(G\), which gives \(t\le r\). As \(t\ge r\),
the rank of \(E\) is \(r\), as claimed.
\end{proof}

\begin{lemma}[Matched profiles]\label{lem:table}
Suppose \(2r\le d<3r\). Either \(\ell_0\le3\), or there is a
\(q\times q\) table of blocks \(EA_iB_j|_W\) with zero diagonal
and every off-diagonal block in a single finite
\(G\le\mathrm{GL}_r(\F)\). Its ordinary rank is at most \(d\),
and \(\ell_0\le q+1\).
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:corner} when \(\ell_0>3\).
Distinct active column profiles have images with zero intersection.
Indeed a distinguishing row test kills one image and is injective
on the other, since its contact is invertible. An active row has
kernel dimension \(d-r<2r\), so it cannot kill two such images.
Transposing the table gives the dual assertion for columns.
Consequently the zero contacts between active profiles form a
partial matching. Call a profile \emph{matched} if it is in this
matching, and let \(q\) be the number of pairs. Keeping
one representative of each matched row and column gives the required
table, which factors through \(\F^d\).

Call a letter a \emph{reset} if its active column outputs consist of
exactly one profile. Every letter has an active output on both sides
by the detection criterion in Lemma~\ref{lem:corner}, since no
letter is zero. The profile actions yield two facts.
\begin{enumerate}
\item If a letter kills an active column \(x\), every active row
output must miss \(x\). Hence \(x\) is matched, and its paired row
is the sole active row output. For every surviving column, the
output profile has a nonzero bit exactly at the rows with active
output. Thus the letter is a reset.
\item If a letter takes an unmatched column to a matched column
\(z\), the row paired with \(z\) must map to zero. Indeed any
active row meets the unmatched input column. It follows that all
surviving column outputs miss that paired row and hence equal \(z\).
This is again a reset.
\end{enumerate}

Following an active column to its first death supplies a reset
by the first fact. A shortest zero word among words starting with
a reset exists, since any reset followed by a zero word kills the
whole table. After the initial reset there is a single surviving
profile until the last step. It cannot repeat, since the intervening
letters could be deleted. A later reset that leaves it alive would
permit starting at that reset. An unmatched profile cannot die
directly by the first fact, and returning from one to a matched
profile would give a later reset by the second fact. Hence all the
surviving profiles are distinct and matched. There are at most \(q\)
of them, giving a zero word of length at most \(q+1\).
\end{proof}

\section{The upper bound at half rank}

Let \(m=m_{\F}(r)\) be the largest integer for which an \(r\)-space
admits \(m-1\) pairwise anticommuting skew-adjoint operators with
square \(-I\), relative to a positive definite inner product.
The Hurwitz--Radon theorem gives \(m_{\R}(r)=\rho(r)\)
\cite{Hurwitz,Radon,Eckmann}. In the complex case, \(j\) generators require
\(2^{\lfloor j/2\rfloor}\mid r\). Indeed the commuting involutions
\(\mathrm{i}J_{2a-1}J_{2a}\) have joint eigenspaces of equal
dimension, since \(J_{2a-1}\) flips precisely the \(a\)-th sign.
For attainment on \(2^s\) dimensions, use
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-\mathrm{i}\\\mathrm{i}&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
The \(2s\) tensor matrices with a string of
\(Z\)'s, then \(X\) or \(Y\), then identities, together with
\(Z^{\otimes s}\), anticommute. Multiplying each by \(\mathrm{i}\)
gives the required skew-adjoint operators. Taking direct sums
shows \(m_{\C}(r)=2\nu_2(r)+2\).

\begin{lemma}\label{lem:span}
A family \(D_1,\ldots,D_p\) of isometries on an \(r\)-space, with
each \(D_i-D_j\) an isometry for \(i\ne j\), has \(p\le m_\F(r)\).
\end{lemma}

\begin{proof}
For real scalars \(x_i\),
\[
 \left(\sum_i x_i D_i\right)^*
 \left(\sum_i x_i D_i\right)
 = \left(\sum_i x_i^2+\sum_{i<j}x_ix_j\right)I .
\]
The scalar form is positive definite. Orthonormalizing for that
form and multiplying all resulting matrices on the left by the
adjoint of the first makes the first \(I\). Polarization gives
the skew-adjoint and anticommutation identities for the other
\(p-1\) matrices.
\end{proof}

Average the inner product over the group in Lemma~\ref{lem:table}.
If a table has at least two matched positions, take two as anchors.
Their column images are complementary to one another and to the
common kernel of their rows, because the cross contacts are
invertible. Choose these as coordinates. The anchor rows, rescaled
by group elements, are the projections onto the opposite axes.
Each remaining column, normalized by its first contact, has form
\((I,C_j,h_j)^{\mathsf T}\), and each remaining row, normalized by
its second contact, has form \((D_i,I,t_i)\).
Here \(D_i,C_j\in G\), and all contacts retain their original
status as zero or in \(G\). The last block is absent when \(d=2r\)
and one-dimensional when \(d=2r+1\).

At \(d=2r\), the diagonal identity gives \(C_j=-D_j\). The
off-diagonal contacts are \(D_i-D_j\). Lemma~\ref{lem:span} gives
\(q-2\le m_\F(r)\). Tables of size below two and the short-word
case already satisfy the desired bound. This proves
\(\ell_0\le m_\F(r)+3\).

\section{Attainment with at most three letters}\label{sec:attainment}

Let \(m=m_\F(r)\). Use the \(m\) unit roots
\[
  a_i=(e_i-e_*)/\sqrt2\qquad (0\le i<m)
\]
in the type-\(A_m\) root space, with real Clifford convention
\(a_i^2=-1\). Its even algebra is generated by \(m-1\) negative
Clifford generators. In fact, if \(b_1,\ldots,b_{m-1}\) is an
orthonormal basis of \(a_0^\perp\), use \(b_i a_0\). The chosen
generators multiply to give the pair products of basis vectors
and hence generate the even algebra. The chosen anticommuting
operators give a representation on \(\F^r\).

The group generated by the type-\(A_m\) unit roots is finite.
A product \(g\) of \(l\) roots acts on vectors by
\(x\mapsto(-1)^l g xg^{-1}\). Each root reflects by interchanging
two coordinates. The kernel has even degree by determinant parity
and commutes with all vectors. An even basis monomial anticommutes
with each basis vector that occurs in it. Commutation with every
basis vector therefore forces an element of the kernel to be scalar.
Clifford conjugation reverses products and negates vectors, so
\(g\bar g=1\) for any unit-root product. The scalar kernel is thus
contained in \(\{\pm1\}\). Let \(G_0\) be the image of the even
subgroup in the chosen representation. Conjugation agrees with the
adjoint there, since the images of the generators \(b_i a_0\)
are skew-adjoint. Thus \(G_0\) consists of isometries. The matrices
\[
  C_i=-a_i a_0,\qquad
  C_i-C_j=-(a_i-a_j)a_0\quad (i\ne j)
\]
belong to \(G_0\), with \(C_0=I\). In these formulas we identify
even Clifford elements with their represented matrices.

In \(\F^r\oplus\F^r\) use the two axes and the \(m\) chart planes
\((u,C_i u)\). The linear map
\[
  L_i(u,w)=(C_i^{-1}w,\, w-C_i u)
\]
cycles the first axis, the second axis and chart \(i\) in that
order, with frame multipliers \(-C_i,C_i^{-1},I\). On another
chart \(j\) it acts by multiplier \(M=C_i^{-1}C_j\). For \(i\ne j\)
the root inner product \(1/2\) gives \(a_i a_j+a_j a_i=-1\), so
\[
 M+M^{-1}=a_0(a_i a_j+a_j a_i)a_0=I,\qquad
 C_j M=C_i M^2=C_i(M-I)=C_j-C_i .
\]
Thus the second coordinate of the image is \(C_j M u\), as required
for chart \(j\). All multipliers lie in \(G_0\).
The lifts \(L_i\) generate a finite group, since a lift is
determined by its permutation of the planes and its multipliers
on the two axes. The copies of the three-cycle on the two axes
and a chart generate the alternating group on the \(n=m+2\) planes.
Inductively, a new chart gives all three-cycles involving it by
conjugating its cycle on the two axes. The alternating group on
at least three old planes acts transitively on the unordered pairs.

Label the planes from \(1\) to \(n\), with the axes at \(1,n\).
For odd \(n\), choose a supplied lift of \((1\,2\,\cdots\,n)\).
For even \(n\), choose lifts of \((1\,2\,\cdots\,n-1)\) and
\((n-2\,\,n-1\,\,n)\). Each chosen letter increases a label by
at most one and the forward steps from \(1\) to \(n\) are
available. Thus the shortest supplied unit word sending \(1\)
to \(n\) has length \(n-1\).

The remaining letter is the projection \(H\) to axis \(1\)
along axis \(n\). It kills axis \(n\) and sends every other
plane to axis \(1\) with multiplier \(I\). Between successive
copies of \(H\), a unit word either sends \(1\) to \(n\) or
has an invertible compression in \(G_0\). Every nonzero word
with a copy of \(H\) is determined by its prefix and suffix in
the finite unit group and its intervening multiplier in \(G_0\).
The generated monoid is therefore finite, its least positive
rank is \(r\), and its first zero costs \(n+1=m+3\) letters.

\paragraph{Irreducible attainment.}
Write \(r=s k\) with \(s=2^{\nu_2(r)}\) and \(k\) odd. Start the
construction at \(s\), which has the same \(m_\F\). On \(\F^k\)
let \(P\) cycle the coordinates and let \(D\) negate the first.
Tensor the first supplied unit with \(P\), any second with \(I\),
and \(H\) with \(D\). The second factors generate a finite group,
so the zero words stay the same and the least positive rank
becomes \(r\).

For a nonzero invariant subspace \(U\), transitivity of the
unit group makes its intersections with the tensor frame planes
all have the same dimension \(t\). Since the square of
\(H\otimes D\) is \(H\otimes I\),
\(U\) splits along the two axes and has dimension \(2t\).
Each nonzero word containing the reset restricts to rank \(t\):
its first reset maps \(U\) onto its first-axis part, and the
rest acts injectively on the surviving frame until death.
The restriction therefore has the same zero words, so the
upper bound, strictly increasing in \(\nu_2(t)\), forces \(s\mid t\).
On the first-axis part, the compressed first unit acts as
\(g\otimes P\) for some invertible \(g\in G_0\), and the reset
acts as \(I\otimes D\). Conjugation gives all individual sign
flips. Thus this part splits into \(k\) coordinate subspaces
of equal dimension \(t_0\le s\). As \(t=kt_0\) and \(k\) is
odd, \(s\mid t_0\), so \(t=r\) and \(U\) is the whole space.
This proves Theorem~\ref{thm:half}.

The real construction at \(r=2\) becomes reducible over \(\C\).
Here the even Clifford algebra is represented by polynomials in a
single operator \(J\) with \(J^2=-I\). Each \(C_i\) commutes with \(J\),
so all lifts and the reset commute with \(J\oplus J\), including
after the scalar tensor factors at \(k=1\). The two complex eigenspaces
of \(J\oplus J\) are nonzero invariant subspaces.

\section{One additional real dimension}

Let \(r\ge2\) and suppose \(\ell_0>\rho(r)+3\) in dimension \(2r+1\).
By Lemma~\ref{lem:table} retain \(q=\rho(r)+3\) matched positions.
Use the same anchor coordinates as before. Now the diagonal relation is
\[
  D_j+C_j=-t_jh_j ,
\]
with \(t_jh_j\) of rank at most one. For \(i\ne j\), \(D_i-D_j\)
agrees with the off-diagonal contact on \(\ker h_j\), and is
therefore isometric there. The symmetric form
\[
  I-D_i^{\mathsf T}D_j-D_j^{\mathsf T}D_i
\]
vanishes on \(\ker h_j\) and on \(\ker h_i\). It has at most one
positive and one negative eigenvalue, since it vanishes on a
space of codimension at most one. Each rotation plane of the
relative orthogonal matrix \(D_i^{\mathsf T}D_j\) contributes a
repeated eigenvalue to the form. It must be zero, giving angle
\(\pm\pi/3\). Its real eigenvalues \(+1,-1\) each occur at most
once. In the transposed table the chart rows are
\((C_j^{\mathsf T},I,h_j^{\mathsf T})\) and the chart columns have
blocks \(I,D_j^{\mathsf T},t_j^{\mathsf T}\) from top to bottom.
Thus \(C_i^{\mathsf T}-C_j^{\mathsf T}\) is isometric on both
\(\ker t_i^{\mathsf T}\) and \(\ker t_j^{\mathsf T}\), with the same
rotation and real-eigenvalue restrictions for their relative matrix.

If \(r\) is even, a pair of charts of equal determinant has no
real eigenvalues in its relative matrix, by parity. Its difference
is isometric everywhere. If either family \(D_i\) or \(C_i\) has
constant determinant, Lemma~\ref{lem:span} already gives a
contradiction. Otherwise, for each \(j\) an opposite-orientation
pair in the \(D\) family forces \(h_j\ne0\). The dual argument
gives \(t_j\ne0\). The diagonal identity gives \(-C_j=D_jR_j\),
where \(R_j\) is the reflection fixing \(\ker h_j\). In application
order the reflection acts first.
Keep the positive-determinant \(D_j\) and replace the negative
ones by \(-C_j\). Two replacements have isometric difference by
the dual test. In a mixed pair the new difference agrees with
the old one on the replaced chart's hyperplane, and the equal
determinants now force isometry everywhere. This produces
\(q-2=\rho(r)+1\) charts forbidden by Lemma~\ref{lem:span}.

If \(r\) is odd then \(q=4\) and there are two remaining charts.
The relative matrix \(D_1^{\mathsf T}D_2\) has exactly one real
eigenline \(E\). The form above has rank one and radical
\(E^\perp\). In particular \(h_1,h_2\ne0\), since otherwise it would
vanish on the whole space. Hence \(\ker h_1=\ker h_2=E^\perp\). Both \(D_j\)
send \(E\) to the same line \(F\). On \(E^\perp\), \(C_j=-D_j\),
so both \(C_j\) send \(E\) to \(F\) as well. The diagonal relation
puts the image of each \(t_j\) in \(F\).

The contact table consequently splits into a line part and its
orthogonal complement. Use \(E\) in the first-axis and chart
columns, \(F\) in the second-axis column, and their corresponding
target lines in the rows. The line table is \(4\times4\) with
zero diagonal and entries \(\pm1\) off the diagonal. It has rank
four, as its reduction modulo two is the invertible all-ones
matrix minus the identity. On the complement the two-anchor
minor has rank \(2(r-1)\). The sum exceeds \(2r+1\), a contradiction.

Padding every balanced generator with a common zero coordinate
preserves all nonempty zero words and the least positive rank.
This attains the bound and proves Theorem~\ref{thm:extra}. The
construction has a common invariant line. Attainment by an
irreducible action in this dimension is a further question.

\section{Sharpness of the scope}\label{sec:boundary}

At odd ranks the balanced complex and real bounds can fail in
dimensions \(2r+1\) and \(2r+2\), respectively. The examples below
show both failures and the necessity of three letters for the
complex rank-one extremum.

Suppose a finite monoid has unit letters permuting \(n\) labelled
lines and a rank-one reset onto the start line, killing exactly the
target among the labelled lines. If the permutations are even and
\(m_\F(s)+2\ge n\), use the balanced planes at rank \(s\) from
Section~\ref{sec:attainment}. Label the two axes as start and target and
choose a lift of each permutation that fixes the unused labels.
Take the direct sum of the corresponding unit letters and of the
two resets. In each factor, a word with a reset is zero exactly when
some gap between successive resets sends start to target. Thus the
zero words agree, and a nonzero product containing a reset has ranks
\(1\) and \(s\) in the two factors. The direct-sum monoid is finite,
has least positive rank \(s+1\), and has the same shortest zero
length as the line action.

\paragraph{Complex first excess at odd rank.}
In three dimensions let \(z=(0,0,1)\) and
\[
  u_j=\frac{(2\cos(2\pi j/5),\,2\sin(2\pi j/5),\,1)}{\sqrt5},
  \qquad 0\le j<5 .
\]
Let \(A\) rotate about \(z\) by \(2\pi/5\), and let \(B\) be the
half-turn about \(u_4-z\). On the six signed lines their permutations
are \((0\,1\,2\,3\,4)\) and \((1\,2)(4\,z)\). To verify the latter,
put \(t=u_4-z\) and \(\varphi=(1+\sqrt5)/2\). In the formula
\(Bx=2t(t^{\mathsf T}x)/(t^{\mathsf T}t)-x\), the coefficient of \(t\)
is \(-1\) at \(z\), \(1\) at \(u_4\), \(0\) at \(u_0,u_3\), and
\(-\varphi\) at \(u_1,u_2\), using
\(u_4^{\mathsf T}u_j=(1+4\cos(2\pi(j-4)/5))/5\).
Since \(u_1+u_2=-\varphi t\), \(B\)
interchanges \(u_1,u_2\), negates \(u_0,u_3\), and sends \(z,u_4\)
to \(-u_4,-z\), respectively. The units permute a finite spanning
set of signed vectors, so their group is finite.

Over \(\C\) take the reset \(H=u_0 f\) with
\(f(x,y,v)=\sqrt5(x+\mathrm i y)/2\).
Then \(f(z)=0\) and \(f(u_j)=\exp(2\pi\mathrm i j/5)\).
Every nonzero gap multiplier is a signed fifth root of unity.
Products with a reset therefore range over a finite set, since
each is given by outer units and one scalar multiplier.
The shortest unit gap from \(0\) to \(z\) has length five.
With \(z\) labelled \(5\), each letter increases the label by at
most one, and four \(A\)'s followed by \(B\) attain the distance.
Thus \(HBA^4H\) is a shortest zero product in the line action.
For odd \(r\ge3\), take \(s=r-1\). The two permutations are even,
and \(m_\C(s)+2\ge6\), so the synchronized action has dimension
\(2r+1\) and shortest zero length seven, above the balanced value five.

\paragraph{Real excess two at odd rank.}
In a scalar action on four real coordinate axes use the units
\((1\,2\,3)\), \((2\,3\,4)\), and the reset
\(e_1(e_1^*+e_2^*+e_3^*)\). It takes three unit letters to reach
axis \(4\) from axis \(1\). All nonzero gap multipliers are \(1\).
For every odd \(r\ge3\), \(s=r-1\) is even and
\(m_\R(s)\ge2\), so four balanced labels suffice to synchronize.
The result has dimension \(2r+2\), least positive rank \(r\), and
shortest zero length five. Thus the value four of the two preceding
real dimensions need not persist.

\paragraph{Three generators at complex rank one.}
In dimension two a mortal alphabet with two singular nonzero
letters has a zero word of length at most two, by rank-one
factorization. With one unit \(A\) and one rank-one letter \(u f\),
a shortest zero is determined by a smallest gap \(j\ge0\) with
\(f(A^j u)=0\). Take \(f(u)\ne0\). The finite-order unit is
diagonalizable, so \(f(A^j u)=\mu^j(a(\lambda/\mu)^j+b)\) for
unit-modulus eigenvalues \(\lambda,\mu\). Both \(a,b\) are nonzero
if a gap exists. Finiteness forces each nonzero value to have
modulus one, since it is the nonzero eigenvalue of a rank-one
word. The distinct points \(a(\lambda/\mu)^j+b\) lie on a circle
centred at \(b\ne0\). At most two lie on the unit circle, and one
can be zero. The ratio thus has order at most three, so \(j\le2\)
and a zero word costs at most four. A zero letter is already
shorter. The complex extremum five at \(r=1\) therefore requires
three supplied matrices.

\paragraph{Lean verification.}
The standalone Lean 4.37.1 project verifies the real and complex
thresholds, including their attaining actions, Lemmas~\ref{lem:corner}--\ref{lem:span},
and the rank-one and excess-dimension examples. The
\href{https://github.com/egilburg/aimath/blob/3c426336e649a9cb3237216c57b1bcdca2762124/exact_half_rank_mortality/verification/CLAIM_MAP.md}{claim map} gives the corresponding declarations and
build and audit instructions. The same project also checks the
Hurwitz--Radon and complex Clifford results used here.

\end{document}